\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}

\usepackage[small,bf,hang]{caption} 

\usepackage[ruled,linesnumbered]{algorithm2e}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{graphicx,subcaption,tikz}
\usepackage{comment,xspace,paralist}							
\usepackage[shortlabels]{enumitem}
\setlist[itemize]{itemsep=2pt,parsep=0pt,topsep=4pt,partopsep=0pt}
\setlist[enumerate]{label=\upshape(\alph*),itemsep=2pt,parsep=0pt,topsep=4pt,partopsep=0pt}	
\usepackage{hyperref}
\usepackage{changepage}
\hypersetup{
    colorlinks=true,
    citecolor = blue,
    linkcolor=blue,
    filecolor=magenta,
    urlcolor=cyan,
}
\usepackage[margin=1in]{geometry}
\usepackage{verbatim}
\usepackage[capitalize]{cleveref}
\usepackage{color}
\usepackage{authblk}

\usetikzlibrary{decorations.pathreplacing, calligraphy}

\definecolor{ptInk}{HTML}{1D2A36}
\definecolor{ptTeal}{HTML}{14665F}
\definecolor{ptSlate}{HTML}{385B80}
\definecolor{ptRust}{HTML}{88451F}
\tikzset{
    pt diagram/.style={
        x=.07\linewidth, y=1cm, font=\small, text=ptInk,
        line cap=round, line join=round, inner sep=1.2pt
    },
    pt set/.style={draw=ptTeal, fill=ptTeal!5, line width=.62pt},
    pt dashed/.style={draw=ptSlate, dash pattern=on 3pt off 2pt, line width=.7pt},
    pt inner/.style={draw=ptTeal, fill=ptTeal!12, line width=.55pt},
    pt edge/.style={draw=ptInk, line width=.85pt},
    pt vertex/.style={circle, fill=ptInk, inner sep=0pt, minimum size=4.6pt},
    pt top/.style={draw=ptRust, line width=.58pt, rounded corners=1.8pt},
    pt bottom/.style={draw=ptSlate, line width=.58pt, rounded corners=1.8pt},
    pt block/.style={draw=ptInk, line width=.55pt, rounded corners=2.2pt}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\Crefname{claim}{Claim}{Claims}
\newtheorem{corollary}[theorem]{Corollary}
\Crefname{subsection}{Subsection}{Subsections}

\Crefname{conjecture}{Conjecture}{Conjectures}
\theoremstyle{definition}

\expandafter\let\expandafter\oldproof\csname\string\proof\endcsname
\let\oldendproof\endproof
\renewenvironment{proof}[1][\proofname]{%
	\oldproof[\normalfont\bfseries #1]%
}{\oldendproof}

\usepackage{libertinus}

\hypersetup{pdftitle={List 3-coloring graphs with no long induced paths}}
\newcommand{\W}{\mathcal W}
\newcommand{\D}{\mathcal D}
\newcommand{\C}{\mathcal C}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\net}{\operatorname{net}}
\newcommand{\CP}{\mathcal P}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}

    \title{List $3$-coloring graphs with no long induced paths}

    \author[1]{Shenwei Huang}

    \author[2]{Yidong Zhou}

	\affil[1] {School of Mathematical Sciences and LPMC, Nankai University, Tianjin 300071, P.R.~China. Email: {\tt shenweihuang@nankai.edu.cn}.}

    \affil[2] {College of Computer Science, Nankai University, Tianjin 300350, China.}

\begin{document}

\maketitle

\begin{abstract}
    For each fixed positive integer $t$, we give a deterministic polynomial-time algorithm for list $3$-coloring graphs with no induced path on $t$ vertices.
    Given an $n$-vertex graph in this class and lists drawn from a common palette of three colors, the algorithm constructs a coloring respecting the lists or determines that none exists.
    For $t\ge3$ its running time is at most $(n+2)^{O(t^{12}\log^4 t)}$.
    The algorithm also finds a coloring of minimum total cost when the allowed vertex-color pairs have integer costs.
\end{abstract}

\section{Introduction}\label{sec:intro}
    All graphs are finite and simple.
    We write $P_t$ for the path on $t$ vertices.
    A graph is \emph{$P_t$-free} if it has no induced subgraph isomorphic to $P_t$.
    A \emph{list assignment} $L$ on a graph $G$ gives each vertex $v$ a set $L(v)\subseteq\{0,1,2\}$.
    An \emph{$L$-coloring} is a map $f\colon V(G)\to\{0,1,2\}$ such that $f(v)\in L(v)$ for every vertex $v$ and $f(u)\ne f(v)$ for every edge $uv$.

    For each fixed $t$, Pilipczuk, Pilipczuk and Rz\k{a}\.zewski~\cite[Theorem~2]{PPR} gave an $n^{O_t(\log^2 n)}$-time algorithm for $3$-coloring $P_t$-free graphs.
    Their algorithm treats lists and extends to vertex-color costs~\cite[Section~3.1]{PPR}.
    For $P_9$-free graphs, Huang and Zhou~\cite[Theorem~1.1]{HZ} and Xiao~\cite[Theorem~1.1]{Xiao} obtained polynomial-time algorithms for list $3$-coloring.
    We give a polynomial bound for every fixed $t$.

    \begin{theorem}\label{main}
        For each fixed positive integer $t$ there is a deterministic polynomial-time algorithm that, given a $P_t$-free graph $G$ and a list assignment $L$, returns an $L$-coloring of $G$ or determines that none exists.
        For $t\ge3$ the total running time is at most $(n+2)^{O(t^{12}\log^4 t)}$, where $n=|V(G)|$.
    \end{theorem}

    Taking $L(v)=\{0,1,2\}$ at every vertex gives the ordinary $3$-coloring algorithm.
    Corollary~\ref{costs} extends the result to minimum-cost colorings.
    The exponent in Theorem~\ref{main} depends on $t$.
    Rz\k{a}\.zewski~\cite[Theorems~1.5 and~2.3]{Rz} proved that ordinary and list $3$-coloring on $P_t$-free graphs are both $\mathrm{W}[1]$-hard when parameterized by $t$ and that, under the Exponential Time Hypothesis, neither problem admits a $g(t)n^{o(t/\log t)}$-time algorithm for any computable $g$.

    \paragraph{Boundary colorings.}
        Suppose that we prescribe colors on a set of vertices.
        Once the prescription is fixed, the coloring problems on the remaining components are independent.
        The difficulty is that a component deep in the recursion may have neighbors in many earlier separators.
        Bounding the number of choices for a single separator does not by itself bound the number of different boundary colorings we have to consider.

        In the $P_9$-free algorithm of Huang and Zhou~\cite[Section~2 and Lemma~8.1]{HZ}, the progress of the recursion is measured by a weighted count of certain small connected induced subgraphs.
        Here we put weights on parts of the sets that describe the boundary.
        Our separation theorem bounds how much of this description a component can inherit from \emph{all} earlier steps.

    \paragraph{Separating old sets.}
        Fix a coloring $f$ for the proof of completeness.
        We construct a family $\W$ of monochromatic sets, each specified by a single vertex or by a bounded number of adjacency tests.
        Here and throughout the introduction, all bounds on description sizes depend only on $t$.
        Each member of $\W$ has a fixed partition.
        Given any probability distribution on an indexed collection of parts, Theorem~\ref{balance} allows us to prescribe the colors of a bounded number of whole members of $\W$.
        After propagating the forced colors, each remaining component meets parts of total weight at most $1-10^{-6}$.
        A part contributes its entire weight even if the component meets it in only one vertex.

        To see why a separation should exist, suppose that every such prescription leaves a component meeting almost all the weight.
        A minimax argument supplies a distribution on short paths between random parts.
        A uniformly chosen vertex of a successful path then has small probability of lying in any given member of $\W$.
        We use this fact to join $t$ paths into a sequence of connected sets in which consecutive sets intersect and nonconsecutive sets are disjoint and anticomplete.
        A shortest path from the first set to the last in the graph induced by their union contains an induced $P_t$.

    \paragraph{Joining paths and controlling the boundary.}
        Two paths ending in the same part may have different ends there.
        The family $\W$ is chosen so that we can join these ends while avoiding edges to unrelated paths.
        In particular, the common neighborhood of two differently colored vertices is monochromatic.
        Either defining vertex joins the ends, and prescribing both colors forces the whole common neighborhood.
        For each part of any other nonsingleton, we use a distribution on joining vertices that may depend on the law of a uniformly sampled vertex of a successful path.
        We obtain $\W$ by deleting sets for which such a distribution may fail to exist.
        Lemma~\ref{descent} shows that an adjacency bound survives the deletions by tracking the deletion stages of two distributions separately.

        The table in Section~\ref{sec:algorithm} enumerates whole sets and their colors.
        It never computes $f$, $\W$ or the partitions in advance.
        Lemma~\ref{step} shows that when we pass to a smaller region we can forget the parts it no longer needs while still specifying colors on whole sets.
        Charging each old set according to the logarithm of its number of retained parts gives a bound on the total number of sets needed at any depth.

\section{Sampling and descriptions of sets}\label{sec:tests}
    We use minimax twice, first to cover vertices by monochromatic sets and then to choose paths between parts of such sets.
    Sampling will let us specify the sets by short sequences of vertices.
    All distributions below are probability distributions on finite sets unless stated otherwise.
    For a distribution $p$ on $\Omega$, let $p(x)$ be the mass of $x\in\Omega$ and put $p(X)=\sum_{x\in X}p(x)$ for $X\subseteq\Omega$.
    When viewing $p$ as a distribution on a larger set we extend it by zero.

    \begin{lemma}[Finite minimax]\label{minimax}

        Let $M=(M_{i,j})$ be a real matrix with finite nonempty row and column index sets $R$ and $C$, and let $u\in\mathbb{R}$.

Suppose that for every probability distribution $\sigma$ on the column set $C$, there exists a row $i\in R$ whose expectation under $\sigma$ is at most $u$, that is,
\[
    \sum_{j\in C} M_{i,j}\,\sigma_j \le u.
\]
Then there exists a probability distribution $\tau$ on the row set $R$ such that for every column $j\in C$, its expectation under $\tau$ is at most $u$, that is,
\[
    \forall\, j\in C,\quad
    \sum_{i\in R} \tau_i\,M_{i,j}\le u.
\]

The assertion also holds with both inequalities reversed.
    \end{lemma}
    
    \begin{proof}
        In the convex hull of the row vectors take a vector $z$ minimizing $\sum_j w_j^2$, where $w_j=\max\{z_j-u,0\}$.
        Such a vector exists by compactness.
        Let $w$ be the vector whose components are $w_j$.
        For each row $y$, the derivative at $z$ in the direction $y-z$ is nonnegative, so $w\cdot y\ge w\cdot z$.
        If $w\ne0$, then $w\cdot z>u\sum_j w_j$. Indeed, For each component $j$:
\begin{itemize}
  \item if $z_j>u$, then $w_j=z_j-u>0$, so
       $ w_j z_j = w_j(w_j+u) = w_j^2 + u\,w_j$;
  \item if $z_j\le u$, then $w_j=0$, so both sides
        $w_j z_j$ and $w_j^2+u\,w_j$ vanish.
\end{itemize}

Hence, in all cases,
$w_j z_j = w_j^2 + u\,w_j$.
Summing over $j$ gives
\[
w\cdot z
= \sum_j w_j z_j
= \sum_j w_j^2 + u\sum_j w_j
= \|w\|_2^2 + u\sum_j w_j.
\]
If $w\neq 0$, then $\|w\|_2^2>0$, and consequently
$w\cdot z > u\sum_j w_j$.
This contradicts the hypothesis for the distribution where column $j$ occurs with probability $w_j/(\sum_jw_j)$.
        Thus every entry of $z$ is at most $u$.
        As $z$ is in the convex hull of the rows of $M$, there exists $\lambda_i\ge 0$ with $i\in R$ such that $\sum_{i} \lambda_i=1$
        and $z$ is a linear combination of rows of $M$ with coefficients $\lambda_i$. 
        The distribution where row $i$ occurs with probability $\lambda_i$ 
        is a claimed distribution.
        Negating the matrix gives the reverse form.
    \end{proof}

    For a sequence $T=(v_1,\ldots,v_q)$ of elements of $\Omega$, the \emph{trace} of $R\subseteq\Omega$ on $T$ is the set of positions $i$ for which $v_i\in R$.
    Entries of a sequence may repeat.
    For an integer $d\ge1$ and a real number $0<\lambda\le1$, put $\net(d,\lambda)=\lceil x\rceil\lceil\log_2 x\rceil$, where $x=1024d/\lambda$.

    \begin{lemma}\label{sample}
        Let $d\ge1$ be an integer, let $0<\lambda\le1$, and let $\mathcal R$ be a family of subsets of a finite set $\Omega$.
        Suppose that for every integer $q\ge0$ and every sequence of $q$ elements of $\Omega$, the members of $\mathcal R$ have at most $(q+1)^d$ distinct traces on that sequence.
        For every distribution $\pi$ on $\Omega$ there is a sequence of $s=\net(d,\lambda)$ elements of $\Omega$ such that the trace size $j(R)$ of each $R\in\mathcal R$ satisfies
        \[
           \pi(R)\ge\lambda\ \Longrightarrow\ j(R)\ge s\lambda/2
           \ \Longrightarrow\ \pi(R)\ge\lambda/8 .
        \]
        In particular the sequence meets all members of measure at least $\lambda$.
    \end{lemma}
    \begin{proof}
        Draw two independent samples of $s$ elements each, with replacement from $\pi$.
        If a displayed implication fails for the first sample, fix an offending $R$ using that sample alone.
        Write $j_1,j_2$ for its two counts: for each $R'\in \mathcal{R}$, $j_1(R')$ and $j_2(R')$ are two independent random variables, each follow a binomial distribution with parameter $(s,\pi(R'))$.
        
        If $\pi(R)\ge\lambda$ and $j_1(R)<s\lambda/2$, the mean $b=s\pi(R)$ of $j_2$ is at least $s\lambda$ and its variance is at most $b$.
        In this case Chebyshev's inequality gives 
        $P[|j_2-b|\ge \frac{b}{4}]\le \frac{Var(j_2)}{b^2/16}\le \frac{16}{b}$, and so with probability at least $1-16/b\ge1/2$, $j_2\ge b-\frac{b}{4}=\frac{3}{4}b\ge \frac{3}{4}s\lambda$.
        If $\pi(R)<\lambda/8$ and $j_1(R)\ge s\lambda/2$, then $j_2\le s\lambda/4$ with probability at least $1/2$ by Markov's inequality.
        In either case, with conditional probability at least $1/2$, we have $L=j_1+j_2\ge s\lambda/2$ 
        and $|j_1-j_2|\ge L/5$.

        Independently for each position, swap the two entries at that position with probability $1/2$.
        This operation preserves the joint distribution of the two samples.
        Fix the $2s$ elements. Consider a set $R$ that hits $L:=j_1+j_2\ge s\lambda/2$ positions in the concatenated sequence. 
The swaps affect the assignment
``first round vs.\ second round'' only at these hitting positions with only one entry in the trace.
For each such position $k$, let
$\varepsilon_k\in\{+1,-1\}$ be an independent random variable:
\begin{itemize}
  \item if, after the swap, the element at this position belongs to the
        first round, it contributes $+1$;
  \item if it belongs to the second round, it contributes $-1$.
\end{itemize}
Each $\varepsilon_k$ is independent and satisfies
$\Pr(\varepsilon_k=\pm1)=\frac12$,
i.e.\ it is a ``uniform sign'' (a Rademacher variable).
        After the swaps the difference $Z=j_1(R)-j_2(R)$ of the two counts is a sum of at most $L$ independent uniform signs $\varepsilon_k$.

        For every real number $u>0$ we have $\mathbb E e^{uZ}\le e^{Lu^2/2}$, since $\cosh(u):=\frac{e^u+e^{-u}}{2}\le e^{u^2/2}$ by Taylor series.
        Applying Markov's inequality with $u=1/5$:
        \begin{align*}
\Pr\!\left(Z\ge\frac{L}{5}\right)
&=\Pr\!\left(e^{uZ}\ge e^{uL/5}\right) \\
&\le \frac{\mathbb{E}\,e^{uZ}}{e^{uL/5}} \\
&\le e^{-uL/5+Lu^2/2}\\
& \le e^{-L/50}.
\end{align*}
Since $-Z$ has the same distribution as $Z$, $\Pr(|Z|\ge L/5)\le 2 e^{-L/50}$.
        By the Union Bound,
        the event that some trace has $L\ge s\lambda/2$ and $|j_1-j_2|\ge L/5$ has probability at most $(2s+1)^d \cdot 2e^{-s\lambda/100}$.
        Since the joint distribution remains the same after the swap,
        this bound holds before the swaps as well.
        By the conditional estimate above, the probability that the first sample fails is at most twice this bound, which is $4(2s+1)^d e^{-s\lambda/100}$.
        Since $x\ge1024$, we have $2s+1\le x^3$ and $s\lambda\ge1024d\log_2 x$.
        Thus $4(2s+1)^d e^{-s\lambda/100}\le4x^{(3-10.24/\ln 2)d}<1$.
    \end{proof}

    \paragraph{Candidate sets.}
        For the remainder of this section and in Sections~\ref{sec:family} and~\ref{sec:balance}, fix an integer $t\ge3$, a nonempty $P_t$-free graph $G$ and a proper $3$-coloring $f$ of $G$.
        Write $G[U]$ for the subgraph induced by $U\subseteq V(G)$ and $G-U$ for $G[V(G)\setminus U]$.
        Write $N(v)$ for the open neighborhood of $v$ and $N(U)$ for the set of vertices outside $U$ with a neighbor in $U$.
        A vertex \emph{sees} another vertex if they are adjacent.
        A set is \emph{monochromatic} if all its vertices have the same color under $f$.
        We use the parameters
        \[
            a=\frac{1}{10^6t^3},\quad \xi=10^{-4},\quad
            c=\frac a{96},\quad d_0=2t+2,\quad
            m=\net(d_0,8c),\quad M=\net(2d_0,c\xi).
        \]
        For a sequence $T$ of vertices and blanks, let $j_T(v)$ count the number of positions occupied by neighbors of $v$.
        A blank is adjacent to no vertex.
        Let 
        \[
        X_T=\{v\in V(G):j_T(v)\ge4c \cdot m\}, \text{ when $T$ has length $m$}.
        \]
        Called \emph{threshold sets}.
        Our \emph{candidate family} $\C$ consists of the singletons, the nonempty common neighborhoods $N(x)\cap N(y)$ with $x\ne y$, and the nonempty $X_T$s.
        The family $\C$ depends only on $G$ and $t$.

        Partition $V(G)$ by putting two vertices in the same \emph{cell} of a sequence if and only if their open neighborhoods have the same trace on it.
        We will use one sequence to define a threshold set and a second sequence to divide it into parts.
        For later use put 
        
        \[
        J=(M+1)^{d_0}, d_1=d_0\lceil\log_2(m+3)\rceil+1.
        \]

    \begin{lemma}\label{trace}
        Let $G$ be a $P_t$-free graph.
        For every integer $q\ge0$, open neighborhoods have at most $(q+1)^{2t+2}$ distinct traces on any sequence of $q$ vertices.
        In particular, a sequence of at most $M$ vertices gives at most $(M+1)^{2t+2}$ cells.

        Let $0<\lambda\le1$, let $\mathcal B\subseteq\C$ and let $\nu$ be a distribution on $\mathcal B$.
        There is a subfamily of at most $\net(d_1,\lambda)$ members of $\mathcal B$ covering every vertex $v$ with $\nu(\{X\in\mathcal B:v\in X\})\ge\lambda$.
    \end{lemma}
    \begin{proof}
        Restrict the centers of the neighborhoods to a color class $A$ and the sampled vertices to another color class $B$.
        Suppose that on some $t$ positions every subset occurs as a trace.
        The vertices $y_1,\ldots,y_t$ at these positions must be distinct, since two occurrences of the same vertex cannot be separated.
        For each $1\le i<t$ we can choose $x_i\in A$ seeing precisely $y_i,y_{i+1}$ among these $t$ vertices.
        The $x_i$ are distinct because their traces differ.
        Since $A$ and $B$ are stable sets, $y_1-x_1-y_2-\ldots-x_{t-1}-y_t$ is an induced path on $2t-1$ vertices, a contradiction.

        We include the short counting argument of the Sauer--Shelah lemma.
        If no $t$ positions realize all subsets, the family of traces on $q$ positions has size at most $\sum_{i=0}^{t-1}\binom qi\le(q+1)^t$.
        Indeed, project the members containing the last position and the members omitting it onto the first $q-1$ positions.
        The union of the two projected families still has no such $t$ positions.
        Their intersection has no $t-1$ positions with all possible traces, since the last position could be added.
        The sizes of the union and intersection sum to the original size, so induction and Pascal's identity give the bound, starting with $q=0$ or $t=1$.
        For a general sequence and a fixed color of the center, all positions of that color are absent from the trace.
        Applying the bound separately to the positions of the other two colors and allowing three choices for the center's color gives at most $3(q+1)^{2t}\le(q+1)^{2t+2}$ traces for $q\ge1$.

        For the last assertion consider a sequence of $q$ members of $\mathcal B$.
        Fix a description of each non-singleton.
        Membership of $v$ in all non-singletons of the sequence is determined by its adjacency to at most $(m+2)q$ vertices, since blank positions have no effect.
        Singleton positions contribute at most $q+1$ patterns.
        Thus the sets $\{X\in\mathcal B:v\in X\}$ have at most $((m+2)q+1)^{d_0}(q+1)\le(q+1)^{d_1}$ traces.
        Here $1+(m+2)q\le(q+1)^{\lceil\log_2(m+3)\rceil}$ by the binomial expansion, since $q^i\ge q$ for integers $i\ge1$ and $q\ge1$.
        Applying Lemma~\ref{sample} to the sets $\{X\in\mathcal B:v\in X\}$ on the ground set $\mathcal B$ with distribution $\nu$ gives the cover, after discarding repetitions.
    \end{proof}

\section{Choosing a family of monochromatic sets}\label{sec:family}
    We seek a subfamily of $\C$ with two properties.
    If two distributions give little mass to every member, independent samples from them should rarely be adjacent.
    We also need a way to join two vertices in a part of a member without introducing unwanted edges.
    We first obtain the adjacency bound for a large family and then show that the bound survives the deletions needed for the second property.

    For distributions $p,q$ on $V(G)$ let $\adj(p,q)=\sum_{v\in V(G)}p(v)q(N(v))$.
    This is the probability that independent vertices with laws $p$ and $q$ are adjacent.
    For a family $\mathcal B$ of vertex sets put $\|p\|_{\mathcal B}=\max_{X\in\mathcal B}p(X)$, with maximum zero for the empty family.
    
    Let $\D$ consist of all nonempty sets $N(x)\cap N(y)$ for which $f(x)\ne f(y)$.
    We do not require $xy\in E(G)$.
    Every vertex in such a common neighborhood must receive the third color.
    Let $\W_0$ consist of the singletons, the members of $\D$ and the monochromatic threshold sets.
    Thus $\D\subseteq\W_0\subseteq\C$, and every member of $\W_0$ is monochromatic.

    Say that a distribution $r$ on $V(G)$ \emph{supports} a nonempty vertex set $Y$ if it is concentrated on one color class and $r(N(v))\ge1-\xi$ for every $v\in Y$.
    Write $\mathcal S(Y)$ for the set of all such distributions.
    For example, for any two fixed vertices in $Y$, a vertex drawn from $r\in\mathcal S(Y)$ is adjacent to both with probability at least $1-2\xi$.
    Put $\rho=c^2$.

    If $\adj(p,q)$ is large, the next lemma finds a member of $\W_0$ of large $p$-mass.
    The important asymmetry is that only $q$ has to give small mass to every member of $\D$.
    The distributions supporting the parts of the member we find are obtained by conditioning $q$.

    \begin{lemma}\label{localize}
        Let $p,q$ be distributions on $V(G)$.
        If $\adj(p,q)\ge a$ and $\|q\|_{\D}\le\rho$, there is an $X\in\W_0$ with $p(X)>\rho/c$ having a partition into at most $J$ nonempty parts with the following property.
        For every part $Y$ there is an $r\in\mathcal S(Y)$ such that $r(T)\le q(T)/c$ for every $T\subseteq V(G)$.
    \end{lemma}
    \begin{proof}
        The six ordered pairs of distinct colors account for all of $\adj(p,q)$, since $f$ is proper.
        For some ordered pair of color classes $A,B$ we therefore have $\sum_{x\in A}p(x)q(N(x)\cap B)\ge a/6=16c$.
        Let $B_0=\{y\in B:p(N(y)\cap A)\ge4c\}$.
        The contribution from $B\setminus B_0$ is $\sum_{y\in B\setminus B_0}q(y)p(N(y)\cap A)\le4c$.
        Consequently $\sum_{x\in A}p(x)q(N(x)\cap B_0)\ge12c$.
        Put $A_0=\{x\in A:q(N(x)\cap B_0)\ge8c\}$.
        The terms indexed by $A\setminus A_0$ contribute at most $8c$ and each other term is at most $p(x)$, whence $p(A_0)\ge4c$.

        We show that no vertex of the third color class $C$ sees much of $B_0$ under $q$.
        For $z\in C$ and $x\in A$, the set $N(z)\cap N(x)$ is empty or belongs to $\D$.
        Counting the pairs with first end in $A$ and second end in $N(z)\cap B_0$ gives
        \[
            4c\,q(N(z)\cap B_0)
            \le\sum_{y\in N(z)\cap B_0}q(y)p(N(y)\cap A)
            =\sum_{x\in A}p(x)q(N(x)\cap N(z)\cap B_0)
            \le\rho,
        \]
        where the last inequality is because $\|q\|_{\D}\le\rho$.
        Thus $q(N(z)\cap B_0)\le c/4$.

        By applying Lemma \ref{trace}, all $N(v)\cap B_0$ have at most $(k+1)^{d_0}$ distinct traces on any sequence of $k$ vertices in $B_0\cup \{\text{blank}\}$. 
        Let $\pi$ be the distribution obtained by moving all $q$-mass outside $B_0$ to the blank,
        namely $\pi(v)=q(v)$ for $v\in B_0$ and $\pi(blank)=1-\sum_{v\in B_0}q(v)$.
        By Lemma~\ref{sample} with $\lambda=8c$ and $\mathcal{R}=\{N(v)\cap B_0:v\in V(G)\}$, there is a sequence $T$ of $m=\net(d_0,8c)$ elements of $B_0\cup \{\text{blank}\}$ such that the trace size $j(N(v)\cap B_0)$ satisfies
        \[
           \pi(N(v)\cap B_0)\ge 8c\ \Longrightarrow\ j(N(v)\cap B_0)\ge 4c\cdot m
           \ \Longrightarrow\ \pi(N(v)\cap B_0)\ge c.
        \]
        Let $X=X_T$.
        The two implications give $A_0\subseteq X$ and $q(N(v)\cap B_0)\ge c$ for every $v\in X$.
        As $c/4<c$ and $B$ is stable, this implies $X\subseteq A$, so $X\in\W_0$ and $p(X)\ge4c>\rho/c$.

        We next partition $X$.
        Symmetric differences of two open neighborhoods have at most $(q_0+1)^{2d_0}$ traces on $q_0$ positions by Lemma~\ref{trace}.
        Apply Lemma~\ref{sample} with distribution $q$ and threshold $c\xi$ to these differences.
        Every symmetric difference of $q$-mass at least $c\xi$ meets the sample.
        Thus two vertices in the same cell have neighborhoods whose symmetric difference has $q$-mass less than $c\xi$.
        Intersect $X$ with the cells and omit empty intersections, obtaining at most $J$ parts.
        For each part $Y$, fix $x_0\in Y$ and condition $q$ on $N(x_0)\cap B_0$, of mass at least $c$, to obtain $r$.
        Then $r(T')\le q(T')/c$ for every $T'\subseteq V(G)$.
        For every $v\in Y$ we have $r(V(G)\setminus N(v))\le q(N(x_0)\setminus N(v))/q(N(x_0)\cap B_0)<\xi$.
        Since $r$ is concentrated on $B$, this proves $r\in\mathcal S(Y)$.
    \end{proof}

    \paragraph{Deletion and the choice of partitions.}
        We will retain all singletons and all members of $\D$.
        Call these sets \emph{protected}.
        At stage $k-1$, call a nonempty set $Y$ \emph{admissible} if for every distribution $q$ on $V(G)$ with $\|q\|_{\W_{k-1}}\le\rho$ there is an $r\in\mathcal S(Y)$ with $\adj(r,q)<a$.
        If some unprotected $X\in\W_{k-1}$ has no partition into at most $J$ nonempty admissible parts, delete one such $X$ and put $\W_k=\W_{k-1}\setminus\{X\}$.
        Otherwise stop.

        Suppose $X$ is deleted at step $k$.
        For \emph{every} partition of $X$ into at most $J$ nonempty parts, there are a part $Y$ of this partition and a distribution $s$ on $V(G)$ such that
        \[
            \|s\|_{\W_{k-1}}\le\rho
            \qquad\text{and}\qquad
            \adj(r,s)\ge a\quad\text{for every }r\in\mathcal S(Y).
        \]
        The choice of $Y$ and $s$ may depend on the partition, but the same $s$ works for all $r\in\mathcal S(Y)$.

        Write $\W=\W_\ell$ for the family when the procedure stops.
        The process is finite because a set is deleted at every step.
        For each unprotected $X\in\W$, fix a partition $\Pi(X)$ into at most $J$ nonempty parts admissible at the final stage.
        For a protected $X$, let $\Pi(X)=\{X\}$.
        We fix these partitions before choosing any of the weights or paths in Section~\ref{sec:balance}.

    To prove the adjacency bound we allow the two distributions to be tested against families at different stages.
    This allows us to interchange their roles without accumulating the loss of a factor $1/c$ from conditioning.

    \begin{lemma}\label{descent}
        For all $0\le i,j\le\ell$ and distributions $p,q$ on $V(G)$,
        \[
            \|p\|_{\W_i}\le\rho/c,\quad \|q\|_{\W_j}\le\rho
            \quad\Longrightarrow\quad
            \adj(p,q)<a .
        \]
    \end{lemma}
    \begin{proof}
        Suppose there is a counterexample with $i+j$ minimum.
        Since $\D\subseteq\W_j$, Lemma~\ref{localize} gives $X\in\W_0$ with $p(X)>\rho/c$ and a partition of $X$ into at most $J$ parts.
        For each part $Y$, the distribution $r\in\mathcal S(Y)$ supplied by that lemma satisfies $\|r\|_{\W_j}\le\|q\|_{\W_j}/c\le\rho/c$.
        The bound on $p$ implies $X\notin\W_i$.
        In particular $i\ge1$, and $X$ was deleted at some step $k$ with $1\le k\le i$.
        Apply the deletion condition to this particular partition.
        It gives a part $Y$ and a witness $s$ with $\|s\|_{\W_{k-1}}\le\rho$.
        Take the distribution $r$ for this $Y$ given by Lemma~\ref{localize}.
        As the witness works for all members of $\mathcal S(Y)$, we have $\adj(r,s)\ge a$.
        The ordered pair $(r,s)$ is a counterexample with indices $(j,k-1)$, whose sum is at most $j+i-1$.
        This contradicts minimality.
    \end{proof}

    Two consequences of the lemma will control the edges between the paths used in the separation argument.
    First, if $\|q\|_{\W}\le\rho$, then $\adj(q,q)<a$ by Lemma~\ref{descent} with $i=j=\ell$, since $\rho\le\rho/c$.
    Second, the vertices that see a substantial part of $q$ can be covered by a bounded number of members of the \emph{final} family.

    \begin{corollary}\label{heavy}
        Let $q$ be a distribution on $V(G)$ with $\|q\|_{\W}\le\rho$, and put $H=\{v:q(N(v))\ge a\}$.
        Then $H$ can be covered by at most $\net(d_1,\rho)$ members of $\W$.
    \end{corollary}
    \begin{proof}
        Assume $H\ne\emptyset$.
        Every distribution $p$ on $H$ satisfies $\adj(p,q)\ge a$, so by Lemma~\ref{descent} with $i=j=\ell$, some member of $\W$ has $p$-mass greater than $\rho/c$.
        Since $\rho/c\ge\rho$, we may apply the reverse form of Lemma~\ref{minimax} with threshold $\rho$ to the incidence matrix with rows indexed by $\W$ and columns indexed by $H$.
        We obtain a distribution on $\W$ under which each vertex of $H$ is covered with probability at least $\rho$.
        Lemma~\ref{trace} gives the cover.
    \end{proof}

\section{Separating a collection of monochromatic sets}\label{sec:balance}
    The aim is to prescribe colors on a bounded number of members of $\W$ so that each remaining component misses a positive fraction of the weight carried by a given collection of parts.
    A part contributes its entire weight to every component it meets.
    We first define the propagation rule used after a prescription.

    For $S\subseteq V(G)$ prescribe the colors of $f$ on $S$.
    Repeatedly color a vertex that has colored neighbors of two different colors, assigning it the remaining color.
    Every assignment agrees with $f$ by induction, since a vertex has no neighbor of its own color.
    Write $\cl_f(S)$ for the final set of colored vertices.
    It is the least superset of $S$ closed under this rule, since every closed superset contains each successive assignment.
    Thus it is independent of the order of propagation and monotone in $S$.
    For a family $\mathcal T$ of sets write $D_f(\mathcal T)=\cl_f(\bigcup\mathcal T)$.
    All closures are taken in the whole graph.

    Put $\theta=10^{-6}$, $\lambda=\theta\rho$ and $h=\net(d_1,\lambda)$.
    Recall that $\Pi(A)$ is the partition fixed for $A\in\W$ in Section~\ref{sec:family}.
    Weights are placed on parts, but the sets on which we prescribe colors are whole members of $\W$.

    \begin{theorem}\label{balance}
        Let $G$ be a nonempty $P_t$-free graph with $t\ge3$, let $f$ be a proper $3$-coloring of $G$, and let $\W$ and its partitions be as in Section~\ref{sec:family} for $f$.
        Let $I$ be a nonempty finite index set.
        For each $i\in I$ choose $A_i\in\W$ and $X_i\in\Pi(A_i)$, allowing repetitions.
        Let $\mu$ be a distribution on $I$.
        There is a family $\mathcal Z\subseteq\W$ of at most $h$ members such that each component $K$ of $G-D_f(\mathcal Z)$ satisfies
        \[
            \mu\big(\{i:X_i\cap K\ne\emptyset\}\big)\le 1-\theta .
        \]
    \end{theorem}
    
    \begin{proof}
        Suppose to the contrary that for every such $\mathcal Z$ there is a component $K$ of $G-D_f(\mathcal Z)$ with $\mu(\{i:X_i\cap K\ne\emptyset\})>1-\theta$.
        We first choose a distribution on paths and then choose vertices to join them.
        We will obtain $t$ connected sets that intersect consecutively and have no contacts between nonconsecutive sets.

        \proofstep{Choosing paths between random parts}
            A rule $R$ specifies, for every ordered pair $(i,j)$, either failure or an induced path with first vertex in $X_i$ and last vertex in $X_j$.
            A one-vertex path is allowed, and each path has fewer than $t$ vertices.
            For each $Y\in\W$ and each fixed rule $R$, draw two indices independently with law $\mu$.
            Charge $\rho$ if $R$ reports failure and $|V(P)\cap Y|/|V(P)|$ if $R$ selects a path $P$.
            Let $\mathbf M(R,Y)$ denote the expected charge.

            Consider any distribution $\nu$ on $\W$.
            By Lemma~\ref{trace} a family $\mathcal Z$ of at most $h=\net(d_1,\lambda)$ members of $\W$ covers every vertex belonging to sets of total $\nu$-weight at least $\lambda$.
            Our assumption supplies a component $K$ of $G-D_f(\mathcal Z)$ meeting parts of total index weight greater than $1-\theta$.
            For each pair $(i,j)$ such that both $X_i$ and $X_j$ meet $K$, take a shortest path in $G[K]$ between their intersections with $K$, breaking ties in a fixed way.
            Otherwise report failure.
            This rule fails with probability less than $2\theta$, by the union bound on the two indices.
            Every path chosen by the rule is induced in $G$.
            Every one of its vertices avoids $\bigcup\mathcal Z$ and thus belongs to sets of total $\nu$-weight less than $\lambda$.
            For a fixed successful pair, averaging the charge over $Y$ with law $\nu$ therefore gives at most $\lambda$.
            It follows that $\sum_{Y\in\W}\nu(Y)\mathbf M(R,Y)\le2\theta\rho+\lambda=3\theta\rho$.
            The matrix $\mathbf M$ has finitely many rows and columns, since the graph and index set are finite. 
            Lemma~\ref{minimax} gives a distribution  on rules for which the expected charge is at most $3\theta\rho$ for every $Y\in\W$.

            A \emph{trial} consists of two independent indices with law $\mu$ and an independent rule with this last distribution.
            Its failure probability $\delta$ is at most $3\theta$, since $\W$ is nonempty and failure alone contributes $\rho\delta$.
            Given success, choose a vertex uniformly from the path and denote its law by $q$.
            For each $Y\in\W$ we have $\rho\delta+(1-\delta)q(Y)\le3\theta\rho$.

            Since $3\theta<1$, we obtain $\|q\|_{\W}\le\rho$.
            In particular $q(v)\le\rho$ for each $v$, since all singletons belong to $\W$.
            Lemma~\ref{descent} gives $\adj(q,q)<a$.

        \proofstep{Joining consecutive paths}
            Let $H=\{v:q(N(v))\ge a\}$ and cover $H$ by a family $\mathcal Z_H\subseteq\W$ of at most $h$ members, using Corollary~\ref{heavy} and $\lambda\le\rho$.
            For every index with $A_i$ a protected nonsingleton, fix a representation $X_i=A_i=N(y_i)\cap N(z_i)$ with $f(y_i)\ne f(z_i)$.
            Discard an index if $A_i$ is a singleton contained in $H$, or if $A_i$ is a protected nonsingleton with both defining vertices in $H$.
            In both cases $X_i\subseteq D_f(\mathcal Z_H)$.
            Indeed, in the second case the defining vertices have distinct colors and belong to $\bigcup\mathcal Z_H$, so propagation colors every common neighbor.
            No discarded part meets a component of $G-D_f(\mathcal Z_H)$, and some such component meets parts of total weight greater than $1-\theta$.
            The discarded weight is therefore less than $\theta$.

            For each remaining index $i$ choose a distribution $r_i$ as follows.
            If $A_i$ is a singleton take its vertex with probability one.
            If $A_i$ is a protected nonsingleton take one defining vertex outside $H$ with probability one.
            If $A_i$ is unprotected, admissibility of $X_i$ and $\|q\|_{\W}\le\rho$ give $r_i\in\mathcal S(X_i)$ with $\adj(r_i,q)<a$.
            In all three cases $r_i$ is concentrated on a single color class and $\adj(r_i,q)<a$.
            For each fixed $x\in X_i$, a vertex drawn from $r_i$ equals or sees $x$ with probability at least $1-\xi$.

            By grouping the remaining indices according to the color of the support of $r_i$, choose a group $I'$ of weight $\alpha=\mu(I')\ge(1-\theta)/3>1/4$.
            Independently for each $j\in\{0,\ldots,t\}$, draw $i_j$ from $\mu$ conditioned on $I'$ and then draw $w_j$ with law $r_{i_j}$.
            For each $1\le j\le t$ draw a fresh rule from the distribution given by Lemma~\ref{minimax}, independently of these choices and of the other rules, and apply it to $(i_{j-1},i_j)$.
            Call this trial $j$.
            Even if an index is repeated, its draws at different positions are independent conditional on the indices.

            If trial $j$ succeeds with path $P_j$, put $Q_j=V(P_j)\cup\{w_{j-1},w_j\}$.
            Require $w_{j-1}$ to equal or see the first vertex of $P_j$ and $w_j$ to equal or see the last vertex.
            Let $E_j$ be the event that trial $j$ fails or at least one of these two attachments fails.
            Conditioning both indices of one trial to belong to $I'$ gives a failure probability of at most $\delta/\alpha^2\le48\theta$.
            Conditional on any indices and any successful path, each attachment fails with probability at most $\xi$.
            Hence $\Pr(E_j)\le48\theta+2\xi<1/1000$.

        \proofstep{Excluding contacts between nonconsecutive sets}
            Two sets \emph{touch} if they intersect or some edge joins them.
            For $1\le j<k\le t$ with $k-j\ge2$, let $E_{jk}$ be the event that both paths exist and at least one of the following holds.
            Either $V(P_j)$ and $V(P_k)$ touch, or an added vertex of one set equals or sees a vertex of the other path.
            These comparisons suffice when the attachments succeed.
            Indeed, the added vertices all have the same color, so no edge joins two of them.
            If a vertex is added to both $Q_j$ and $Q_k$, its attachment in $Q_k$ makes it equal or adjacent to a vertex of $P_k$.
            This is already a comparison between an added vertex of $Q_j$ and $P_k$.

            To estimate $\Pr(E_{jk})$, independently sample a uniform vertex from each successful path.
            These auxiliary draws are used only to bound probabilities.
            For one trial let $F_v$ denote the event of success and selection of vertex $v$.
            In the original experiment with two unrestricted indices $i,i'$ we have $\Pr(F_v)=(1-\delta)q(v)$.
            Thus the joint probability of success and selection of $v$ in a restricted trial is
            \[
                u(v)=\frac{\Pr(F_v,\ i\in I',\ i'\in I')}{\alpha^2}
                \le \frac{(1-\delta)q(v)}{\alpha^2}\le16q(v).
            \]
            In particular, $u$ is a subprobability measure.
            We have not conditioned again on success.
            Nonconsecutive trials use disjoint independent draws.
            The probability that both trials succeed and their sampled vertices are equal or adjacent is at most
            \[
                16^2\left(\sum_v q(v)^2+\adj(q,q)\right)\le256(\rho+a).
            \]
            If the paths touch, their uniform samples detect a contact with conditional probability at least $1/t^2$, since each path has fewer than $t$ vertices.
            Thus the probability that the two paths exist and touch is at most $256t^2(a+\rho)$.

            For a comparison of an added vertex of $Q_j$ with $P_k$, drop the requirement that trial $j$ succeed.
            The added vertex was drawn independently of trial $k$.
            Its law $r$ is convex combination of the $r_i$ with $i\in I'$, so $\adj(r,q)<a$ and $\sum_v r(v)q(v)\le\rho$.
            Using $u\le16q$, the probability that trial $k$ succeeds and its sample equals or sees the added vertex is at most $16(a+\rho)$.
            A contact with $P_k$ is detected with conditional probability at least $1/t$.
            Each of the two added vertices therefore contributes at most $16t(a+\rho)$ to the bound.
            Interchanging $j$ and $k$ gives two further contributions with this bound.
            Hence
            \[
                \Pr(E_{jk})\le(256t^2+64t)(a+\rho)<1/(1000t),
            \]
            since $\rho\le a=1/(10^6t^3)$.

        \proofstep{Avoiding all bad events}
            Group the random choices into independent variables, one pair $(i_j,w_j)$ at each position and one rule for each trial.
            Regard two different events as neighbors if their sets of variables intersect.
            Each event involves at most two trials.
            For each involved trial, only that trial and its immediate predecessor and successor can share any of its variables.
            This gives at most six trial positions, each of which occurs in one single-trial event and at most $t$ two-trial events.
            Hence an event has at most six neighbors of the form $E_j$ and at most $6t$ of the form $E_{jk}$.

            We give the conditional probability argument of the Lov\'asz local lemma for these bounds.
            Give each $E_j$ the number $x_E=1/100$ and each $E_{jk}$ the number $x_E=1/(100t)$.
            Then $\Pr(E)\le x_E/2$ and the sum of the numbers over the neighbors of any event is at most $12/100$.
            For a family $\mathcal A$ of events write $B(\mathcal A)$ for the event of avoiding all of them.
            By induction on $|\mathcal A|$ we have $\Pr(B(\mathcal A))>0$ and $\Pr(E\mid B(\mathcal A))\le x_E$ for every $E\notin\mathcal A$.
            This holds for the empty family.
            For a nonempty family, positivity follows by removing one event and using the induction hypothesis, since each number is less than one.
            Split $\mathcal A$ into the neighbors $\mathcal B$ of $E$ and the remaining family $\mathcal R$.
            The event $E$ is independent of $B(\mathcal R)$ because the latter uses disjoint variables.
            If $\mathcal B$ is empty this gives the claim directly.
            Otherwise the induction hypothesis and the union bound give $\Pr(B(\mathcal B)\mid B(\mathcal R))\ge 1-\sum_{F\in\mathcal B}x_F\ge1/2$.
            Consequently $\Pr(E\mid B(\mathcal A))\le\Pr(E\mid B(\mathcal R))/\Pr(B(\mathcal B)\mid B(\mathcal R))\le2\Pr(E)\le x_E$.
            This proves the induction.

        \proofstep{Extracting an induced path}
            Fix an outcome avoiding every bad event.
            Each $Q_j$ induces a connected graph because both attachments succeed.
            For $j<t$ we have $w_j\in Q_j\cap Q_{j+1}$.
            The absence of $E_{jk}$ and the argument about added vertices imply that nonconsecutive sets are disjoint and anticomplete.

            Let $F=G[\bigcup_{j=1}^t Q_j]$, which is connected.
            Since $t\ge3$, the sets $Q_1$ and $Q_t$ are disjoint, so $w_0\ne w_t$.
            Give $w_0$ label $1$ and $w_t$ label $t$.
            Give each other vertex any label $j$ for which it belongs to $Q_j$.
            Labels of adjacent vertices differ by at most one, since nonconsecutive sets are anticomplete.
            A shortest $w_0$--$w_t$ path in $F$ has at least $t-1$ edges.
            It is induced in $G$ because $F$ is an induced subgraph of $G$.
            Its first $t$ vertices give the desired contradiction.
    \end{proof}

\section{The algorithm}\label{sec:algorithm}
    We bound the size of a boundary description in a recursion guided by $f$.
    We then enumerate whole candidates and their colors without knowing $f$.

    \subsection{Forgetting old sets}
        We identify a component with its vertex set.
        Recall that $D_f(\mathcal T)=\cl_f(\bigcup\mathcal T)$, with the closure taken in the whole graph.
        The following observation concerns arbitrary vertex sets.
        Once we have propagated from $\mathcal Z$, the effect of further prescriptions inside a remaining component $K$ depends only on the sets that meet $K$.

        \begin{lemma}\label{forget}
            Let $f$ be a proper $3$-coloring of a graph $G$, and let $\mathcal T,\mathcal Z$ be families of subsets of $V(G)$.
            Let $K$ be a component of $G-D_f(\mathcal Z)$ and put $\mathcal T_K=\{X\in\mathcal T:X\cap K\ne\emptyset\}$.
            Then
            \[
                D_f(\mathcal T\cup\mathcal Z)\cap K
                =D_f(\mathcal T_K\cup\mathcal Z)\cap K .
            \]
            Every component of $G-D_f(\mathcal T\cup\mathcal Z)$ contained in $K$ remains a component of $G-D_f(\mathcal T_K\cup\mathcal Z)$.
        \end{lemma}
        \begin{proof}
            The right side of the equality is contained in the left side by monotonicity.
            Follow a propagation order from $\bigcup(\mathcal T\cup\mathcal Z)$.
            Every initially prescribed vertex in $K$ belongs to a retained set.
            If a vertex of $K$ is forced, any forcing neighbor inside $K$ belongs to $D_f(\mathcal T_K\cup\mathcal Z)$ by induction.
            A forcing neighbor outside $K$ lies in $N(K)\subseteq D_f(\mathcal Z)$, so it too belongs to $D_f(\mathcal T_K\cup\mathcal Z)$.
            These vertices have the same colors  in both propagations ({\color{blue} again by induction}), giving the other inclusion.
            The vertices left inside $K$ are therefore unchanged, and $N(K)$ is still entirely prescribed.
            This proves the assertion about components.
        \end{proof}

        Now let $G$ be a nonempty $P_t$-free graph with $t\ge3$ and fix a proper $3$-coloring $f$.
        Use the family $\W$ and the partitions $\Pi$ of Section~\ref{sec:family} for this $f$.
        A \emph{region} is a nonempty set $U\subseteq V(G)$ for which $G[U]$ is connected.
        A \emph{description} of $U$ consists of a sequence of members of $\W$ and, for each occurrence of a member $X$, a nonempty selection of the parts of $\Pi(X)$.
        Repetitions are allowed.
        Write $A$ for the union of the selected parts and $B$ for the union of the whole members.
        We require that
        \[
            U\text{ is a component of both }G-\cl_f(A)\text{ and }G-\cl_f(B).
        \]
        Since $A\subseteq B$ and $U$ is connected, this condition is equivalent to $N(U)\subseteq\cl_f(A)$ and $U\cap\cl_f(B)=\emptyset$.
        The first inclusion ensures that the selected parts already determine the boundary.
        The second condition allows the algorithm to prescribe the whole members without coloring any vertex of $U$.

        To see why the two conditions are distinct, consider the path $y,x,w,u,z$ with colors $0,1,0,1,2$ in this order.
        Put $A=\{y\}$ and $B=\{y,w\}=N(x)$.
        We have $\cl_f(A)=A$ and $\cl_f(B)=B$.
        The set $\{u,z\}$ is a component after removing $B$ but not after removing $A$.
        Prescribing $z$ in addition to $B$ forces $u$, whereas prescribing $z$ in addition to $A$ does not.
        Conversely, the component $\{x,w,u,z\}$ after removing $A$ contains a vertex of $B$.

        Put $L_* = 1+\lceil\log_2 J\rceil$ and $b=\lceil4(h+1)L_*/\theta\rceil$.
        For $1\le k\le J$ put $w(k)=1+(\ln k)/L_*$, and put $w(0)=0$.
        The \emph{cost} of a description is the sum of $w(k)$ over the occurrences, where $k$ counts the selected parts of the occurrence in question.
        Since $1\le w(k)\le2$ for $1\le k\le J$, this cost bounds the number of occurrences.
        The empty sequence describes every component of $G$ at cost zero.

        The next lemma bounds the cost of the description passed to each child.
        We shall apply Lemma~\ref{forget} twice, first to compare propagation from $A$ and $B$ inside $U$, and then to discard old parts separately for each child.

        \begin{lemma}\label{step}
            Suppose $U$ has a description of cost at most $b$, with unions $A\subseteq B$ as above.
            There is a family $\mathcal Z\subseteq\W$ of at most $h+1$ members such that, writing $Z=\bigcup\mathcal Z$, the set $S=U\cap\cl_f(B\cup Z)$ is nonempty and every component of $G[U\setminus S]$ has a description of cost at most $b$.
        \end{lemma}
        \begin{proof}
            Let the description have $r$ occurrences with $k_1,\ldots,k_r$ selected parts, respectively, and let $P$ be its cost.
            If $r>0$, give each selected part in occurrence $i$ weight $1/(rk_i)$.
            These weights sum to one, counting repetitions separately.
            Apply Theorem~\ref{balance} to the indexed parts with these weights to obtain at most $h$ new members of $\W$.
            If $r=0$, start with no new members.
            Add the singleton of any vertex in $U$ to form $\mathcal Z$, and put $Z=\bigcup\mathcal Z$.
            Then $S=U\cap\cl_f(B\cup Z)$ is nonempty.
            If $r>0$, each component of $G-\cl_f(Z)$ still meets selected parts of total weight at most $1-\theta$, since adding a singleton can only shrink or split components.

            \proofstep{The two component conditions}
                Apply Lemma~\ref{forget} with component $U$, initial family $\{A\}$ in the role of $\mathcal Z$ and additional family $\{B,Z\}$ in the role of $\mathcal T$.
                This is possible because $U$ is a component of $G-\cl_f(A)$.
                Of the two additional sets only $Z$ meets $U$.
                Since $A\subseteq B$, the lemma gives
                \[
                    U\cap\cl_f(B\cup Z)=U\cap\cl_f(A\cup Z)=S.
                \]
                Consider a component $V$ of $G[U\setminus S]$.
                Its external neighborhood lies in $N(U)\cup S\subseteq\cl_f(A\cup Z)$, and $V$ avoids $\cl_f(B\cup Z)$.
                Thus $V$ is a component of $G\setminus \cl_f(A\cup Z)$ and a component of $G\setminus \cl_f(B\cup Z)$.

                Let $K$ be the component of $G-\cl_f(Z)$ containing $V$, which exists since $\cl_f(Z)\subseteq\cl_f(B\cup Z)$.
                In each old occurrence retain precisely the previously selected parts that meet $K$.
                Discard the occurrence if none remain.
                Add a new occurrence of each member of $\mathcal Z$, with all its parts selected.
                Write $A'$ and $B'$ for the new unions of selected parts and whole members, respectively.

                Apply Lemma~\ref{forget} with this $K$, with $\mathcal Z$ as just chosen, and with $\mathcal T$ the family of old selected parts.
                Repetitions do not affect a union.
                The union of $\mathcal T\cup\mathcal Z$ is $A\cup Z$ and that of $\mathcal T_K\cup\mathcal Z$ is $A'$.
                Thus $V$ is a component of $G-\cl_f(A')$.
                In particular $N(V)\subseteq\cl_f(A')$.
                Since $A'\subseteq B'\subseteq B\cup Z$, the set $\cl_f(B')$ contains $N(V)$ and is disjoint from $V$.
                Hence $V$ is also a component of $G-\cl_f(B')$.

            \proofstep{Bounding the cost}
                Let $k'_i$ be the number of parts kept in occurrence $i$, taking $k'_i=0$ if it was discarded.
                For $r>0$ the weight of the selected parts that meet $K$ is $\sum_{i=1}^r k'_i/(rk_i)\le1-\theta$.
                Consequently $\sum_{i=1}^r(1-k'_i/k_i)\ge\theta r$, which also holds for $r=0$.
                For $k'_i>0$ the inequality $-\ln x\ge1-x$ at $x=k'_i/k_i$ gives $w(k_i)-w(k'_i)\ge(1-k'_i/k_i)/L_*$.
                This bound also holds for $k'_i=0$ since $w(k_i)\ge1$.
                The total decrease on old occurrences is therefore at least $\theta r/L_*\ge\theta P/(2L_*)$.
                The new occurrences cost at most $2(h+1)$.
                The resulting description has cost at most $(1-\theta/(2L_*))P+2(h+1)\le b$, by the choice of $b$.
        \end{proof}

    \subsection{A table independent of the solution}
        We now work with the input $G,L$.
        If $G$ is empty, return the empty coloring.
        If any list is empty, report failure.
        For $t=1$ the only promised graph is empty, and for $t=2$ a promised graph has no edges, so any choice from each list suffices.
        Henceforth let $t\ge3$.
        Fix an ordering of the vertices for all enumerations and tie breaking.

        \paragraph{Partial colorings.}
            Enumerate $\C$ by taking all singletons, all common neighborhoods of pairs of distinct vertices and all threshold sets for sequences of length $m$ over the vertices and a blank.
            Omit empty sets.
            This enumeration uses only $t$ and $G$.

            For $k\in\{b,b+h+1\}$ construct a list $\CP_k$ of partial colorings.
            Choose at most $k$ members of $\C$ and assign one of the three colors to each chosen member.
            Try every choice, including the empty one.
            Discard inconsistent assignments on overlaps, colors outside the lists and monochromatic edges.
            If any uncolored vertex has neighbors of all three colors already assigned, discard the choice.
            Otherwise, if some uncolored vertex has neighbors of two distinct assigned colors, give the first such vertex the remaining color and repeat the checks.
            If no rule applies, record the resulting colored domain and coloring as $(D,g)$.
            Each propagation colors a new vertex, so the process terminates.

            For any $L$-coloring $f$, consider its family $\W$ and let $\mathcal A\subseteq\W$ have at most $k$ members.
            The list $\CP_k$ contains $(D_f(\mathcal A),f|_{D_f(\mathcal A)})$.
            Indeed, all members of $\mathcal A$ are monochromatic candidates, and when they receive their colors in $f$, every forced assignment agrees with $f$.
            Thus none of the rejection rules applies and the resulting domain is the closure defined in Section~\ref{sec:balance}.

        \paragraph{States.}
            For every $(D,g)\in\CP_b$ and every component $U$ of $G-D$, create a state $(U,p)$ with $p=g|_{N(U)}$.
            Merge states with the same region and the same coloring of its entire external neighborhood.
            We seek a coloring of $G[U]$ respecting the lists and compatible with $p$ across every edge from $U$ to $N(U)$.
            The colors on $D\setminus N(U)$ play no role in the state.

        \paragraph{Transitions.}
            Process the states in increasing order of $|U|$.
            At $(U,p)$ try all $(D,g)\in\CP_{b+h+1}$ with $S=U\cap D\ne\emptyset$.
            Use the trial coloring $g$ only on $S$.
            Check that $q=p\cup(g|_S)$ is a proper coloring of $G[N(U)\cup S]$ respecting the lists.
            For each component $V$ of $G[U\setminus S]$, every neighbor outside $V$ is either in $S$ or outside $U$, so $N(V)\subseteq S\cup N(U)$.
            Require the state $(V,q|_{N(V)})$ to be present and successful.
            A missing child state rules out this trial.
            If $S=U$, there is no child to check.
            Mark $(U,p)$ successful if some trial passes all these tests, and store that trial and its child states.
            At the end accept if and only if every component of $G$ has a successful state with empty boundary.
            These states are present by the empty choice.

        \begin{proof}[Proof of Theorem~\ref{main}]
            Every child has fewer vertices than its parent because $S\ne\emptyset$.
            Thus every required child state that is present has already been processed.
            By induction on $|U|$, every successful state has a coloring as intended.
            The coloring on $S$ from the stored trial agrees with the boundary constraints and respects the lists.
            Each child coloring respects every edge between that child and $N(U)\cup S$, since every endpoint outside the child on such an edge belongs to the child's recorded boundary.
            Distinct children have no edges between them.
            Their colorings therefore combine with the coloring on $S$ to give the required coloring on $U$.
            In particular, an accepting computation yields an $L$-coloring by following stored trials from the components of $G$.
            The sets $S$ colored at the visited states are nonempty and pairwise disjoint, so reconstruction visits at most $n$ states.

            \proofstep{Completeness}
                Fix an $L$-coloring $f$ and a family $\W$ for $f$ as in Section~\ref{sec:family}.
                We prove by induction on $|U|$ that whenever $U$ has a description of cost at most $b$, the state $(U,f|_{N(U)})$ is present and successful.
                Let $\mathcal T$ consist of the distinct whole members occurring in that description.
                There are at most $b$ such members, and $U$ is a component of $G-D_f(\mathcal T)$ by the second component requirement.
                Presence follows from $\CP_b$.
                Take $\mathcal Z$ from Lemma~\ref{step}.
                The choice of $\mathcal T\cup\mathcal Z$ with its colors in $f$ gives a trial in $\CP_{b+h+1}$.
                It has a nonempty intersection $S$ as in that lemma and agrees with $f$ on $S$.
                Every child $V$ has a description of cost at most $b$ by Lemma~\ref{step}.
                The test at the parent requests precisely $(V,f|_{N(V)})$, since $N(V)\subseteq N(U)\cup S$ and the coloring on this union agrees with $f$.
                The induction hypothesis gives presence and success for each requested child, so the trial passes.
                Every component of $G$ has the empty description, proving completeness.
                This argument only needs to establish success for states arising from a fixed solution.
                It does not assume that the table recognizes all extendible boundary colorings of all regions.

            \proofstep{Total running time}
                Write $N=n+2$.
                Before removing duplicates the number of candidates is at most $C_0=n+n^2+(n+1)^m\le N^{2m+4}$.
                We enumerate colored choices using $k$ slots, each empty or containing a candidate with a specified color.
                This gives at most $(1+3C_0)^k\le N^{(2m+6)k}$ choices, including all discarded trials.
                Direct scans of the graph take polynomial time in $N,m,k$ per choice, including propagation.

                Put $P_0=N^{(2m+6)(b+h+1)}$.
                The state table has at most $nP_0$ entries before merging.
                A key comprises a vertex bit vector for $U$ and the boundary colors, using a fourth symbol off $N(U)$.
                Even pairwise comparisons to merge duplicates and sort the states take only $P_0^2$ times a polynomial in $N,m,b,h$.
                Each state tries at most $P_0$ partial colorings and each trial makes at most $n$ child lookups.
                With a linear scan of the table for each lookup, the total time for table construction, all transitions and reconstruction is at most $P_0^3$ times a polynomial in $N,m,b,h$.

                The definition of $\net$ gives $m,M=O(t^4\log t)$.
                Since $J=(M+1)^{d_0}$ and $d_1=d_0\lceil\log_2(m+3)\rceil+1$, both $L_*$ and $d_1$ are $O(t\log t)$.
                We have $1/\lambda=1/(\theta c^2)=O(t^6)$, so $h=O(t^7\log^2 t)$ and $b=O(t^8\log^3 t)$.
                Thus $(2m+6)(b+h+1)=O(t^{12}\log^4 t)$.
                The integer $J$ needs only $O(t\log t)$ bits, and all ceilings of binary logarithms used by the algorithm can be evaluated by comparing integers with powers of two after clearing denominators.
                The threshold comparisons use rational arithmetic.
                The algorithm never enumerates partitions or selections of parts, nor does it compute the distributions, $\W$ or the real-valued costs of descriptions.
                This proves the stated deterministic time bound.
        \end{proof}

\section*{Use of generative AI} 

    The proof presented in this paper was developed through a series of discussions with ChatGPT-6.3 (OpenAI).
    The entire proof has been formally verified in Lean~4.
    The authors have verified all arguments and take full responsibility for the content of the paper.

\end{document}